\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=5.85in,textheight=8.73in,centering]{geometry}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Two independence results for Marstrand's projection theorem},pdfauthor={Yongxi Lin}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathcal H}
\newcommand{\hd}{\dim_{\mathrm H}}
\newcommand{\MP}{\mathsf{MP}_{\mathrm{coan}}}
\newcommand{\CH}{\mathsf{CH}}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\MPB}{\mathsf{MP}_{\mathrm{Bor}}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\MA}{\mathsf{MA}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Reals}{2^\omega}
\newcommand{\ang}{[0,\pi)}
\begin{document}
\title[Independence and Marstrand's projection theorem]{Two independence results for Marstrand's projection theorem}
\author{Yongxi Lin}
\date{}
\subjclass[2020]{Primary 28A78, 03E35. Secondary 03E15, 28A80}
\keywords{Marstrand's theorem, coanalytic sets, Borel codes, continuum hypothesis, axiom of choice}
\begin{abstract}
We prove two relative independence results for the dimension conclusion of Marstrand's projection theorem. For coanalytic plane sets, and also for $\Sigma^1_2$ plane sets, the assertion is independent of ZFC together with the continuum hypothesis. In the positive model each $\Sigma^1_2$ set contains an analytic subset of the same Hausdorff dimension. In $L$ we construct coanalytic counterexamples of every dimension in $(0,1]$. For Borel plane sets the assertion is independent of ZF. If the real line is a countable union of countable sets, we construct a Borel set of dimension one whose projections all have dimension zero. ZF proves the projection theorem for every set with a Borel code.
\end{abstract}
\maketitle

\section{Introduction}
For $\theta\in\ang$ write $u_\theta=(\cos\theta,\sin\theta)$ and identify orthogonal projection onto $\R u_\theta$ with the scalar map $\pi_\theta x=x\cdot u_\theta$. In ZFC the Marstrand--Mattila projection theorem \cite{Marstrand,Mattila} gives
\begin{equation}\label{eq:mp}
  \hd \pi_\theta E=\min\{1,\hd E\}
  \qquad\text{for almost every }\theta\in\ang
\end{equation}
whenever $E\subseteq\R^2$ is analytic. Here $\hd$ denotes Hausdorff dimension. The exceptional set has Lebesgue outer measure zero and may depend on $E$.

Under the continuum hypothesis (CH), Davies \cite{Davies} constructed a plane set of dimension one whose projections all have dimension zero. Richter \cite[Theorems A and B]{Richter} showed that under $V=L$ such a set can be coanalytic. Since $V=L$ implies CH, one can ask whether CH alone ensures the existence of a coanalytic counterexample.

Write $\MP$ for the assertion that \eqref{eq:mp} holds for every coanalytic plane set. All projective pointclasses in this paper are boldface, so real parameters are allowed.

\begin{theorem}\label{thm:main}
Assume that $\ZFC$ is consistent. Then $\MP$ is independent of $\ZFC+\CH$. More precisely, the following theories are both consistent.
\[
  \ZFC+\CH+\MP \qquad\text{and}\qquad
  \ZFC+\CH+\neg\MP .
\]
\end{theorem}

The same two models settle the corresponding question for the larger class of $\Sigma^1_2$ sets.

\begin{corollary}\label{cor:sigma-two}
Assume that $\ZFC$ is consistent. Then the assertion that \eqref{eq:mp} holds for every $\Sigma^1_2$ plane set is independent of $\ZFC+\CH$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:preserve} gives a model of $\ZFC+\CH$ in which \eqref{eq:mp} holds for every $\Sigma^1_2$ plane set. In the model of $\ZFC+\CH+\neg\MP$ from Theorem~\ref{thm:main}, a coanalytic counterexample is already a $\Sigma^1_2$ counterexample, since $\Pi^1_1\subseteq\Sigma^1_2$.
\end{proof}

The key to the positive direction is to separate the construction of a witness from its preservation. Under Martin's axiom $(\MA)$ and $\neg\CH$, Zindulka's theorem \cite{Zindulka} allows us to find a Borel subset of full Hausdorff dimension inside each coanalytic set. We then force CH while preserving these witnesses. The argument gives analytic witnesses for all $\Sigma^1_2$ sets.

For the converse, Richter's one-dimensional example suffices. We give a separate construction to control the set of angles occupied by the example. Restricting these angles yields counterexamples of every dimension strictly between zero and one, answering \cite[Question 4]{Richter} under $V=L$.

The role of real codes in the preservation argument leads to a second question. Without choice, a set in the $\sigma$-algebra generated by the open sets need not have a Borel code. Write $\MPB$ for the assertion that \eqref{eq:mp} holds throughout this $\sigma$-algebra on $\R^2$.

\begin{theorem}\label{thm:zf}
Assume that $\ZF$ is consistent. Then $\MPB$ is independent of $\ZF$.
\end{theorem}

Sections~\ref{sec:positive} and~\ref{sec:negative} use ZFC. In Section~\ref{sec:zf} we work in ZF and show that \eqref{eq:mp} holds for every plane set with a Borel code. We then construct a Borel counterexample in the Feferman--L\'evy model.

\section{Preserving subsets of full dimension}\label{sec:positive}

The following case of Zindulka's theorem applies even though $\HH^s$ on $\R^2$ need not be $\sigma$-finite. We include the short proof.

\begin{lemma}[{\cite[Theorem 1.1]{Zindulka}}]\label{lem:add}
Assume $\MA+\neg\CH$. If $s>0$ and $\HH^s(A_\alpha)=0$ for each $\alpha<\omega_1$, where $A_\alpha\subseteq\R^2$, then
$\HH^s(\bigcup_{\alpha<\omega_1}A_\alpha)=0$.
\end{lemma}

\begin{proof}
Fix $\delta,\eta>0$ and let $\mathcal B$ be the countable family of open balls with rational centers and radii and diameter less than $\delta$. Order the families $p\subseteq\mathcal B$ with
\[
               c(p)=\sum_{U\in p}(\diam U)^s<\eta
\]
by reverse inclusion, so that adding balls strengthens a condition.

For each $p$ choose a finite $F\subseteq p$ with
$2c(p\setminus F)<\eta-c(F)$. This is possible since the tail cost tends to zero and $c(p)<\eta$. Two conditions with the same $F$ have a common extension given by their union. There are only countably many choices of $F$, so the order has the countable chain condition.

For each $\alpha$, the conditions covering $A_\alpha$ are dense. Indeed, starting with $p$, add a cover from $\mathcal B$ of cost less than $\eta-c(p)$. Such covers exist by Hausdorff nullity, since an arbitrary cover at a sufficiently small scale can be enlarged to rational balls with at most a fixed factor in the positive diameters and arbitrarily small total cost for singletons.

As $\aleph_1<2^{\aleph_0}$, Martin's axiom gives a filter meeting all these dense sets. Its union is a countable family of balls covering every $A_\alpha$. Each finite subfamily is contained in a single condition by directedness, so the total cost is at most $\eta$. Both $\eta$ and $\delta$ were arbitrary.
\end{proof}

\begin{proposition}\label{prop:full}
Assume $\MA+\neg\CH$. Every coanalytic $E\subseteq\R^2$ contains a Borel subset of the same Hausdorff dimension. Every $\Sigma^1_2$ set in the plane contains an analytic subset of the same Hausdorff dimension.
\end{proposition}

\begin{proof}
Recall that a coanalytic subset of a Polish space is an increasing union of $\omega_1$ Borel sets \cite[Theorem 4.3.17]{Srivastava}. One obtains this decomposition by assigning a tree to each point in a Borel fashion, with membership equivalent to well-foundedness. Removing terminal nodes successively, taking intersections at limits, gives a Borel test for extinction by any fixed countable stage. Every well-founded tree on $\omega$ becomes empty at a countable stage.

For coanalytic $E$ write $E=\bigcup_{\alpha<\omega_1}E_\alpha$ using this decomposition. For $\Sigma^1_2$ sets, write $E$ as the projection of a coanalytic subset of $\R^2\times\omega^\omega$ and project its Borel pieces. In the latter case the $E_\alpha$ are analytic and again increasing.

Put $d=\sup_{\alpha<\omega_1}\hd E_\alpha$. For each $s>d$, Lemma~\ref{lem:add} gives $\HH^s(E)=0$. Thus $\hd E=d$. Choose $\alpha_n<\omega_1$ with $\sup_n\hd E_{\alpha_n}=d$. Then $\beta=\sup_n\alpha_n<\omega_1$ and monotonicity gives $\hd E_\beta=d$.
\end{proof}

\begin{proposition}\label{prop:preserve}
If $\ZFC$ is consistent, there is a model of $\ZFC+\CH$ in which both conclusions of Proposition~\ref{prop:full} hold. In this model every $\Sigma^1_2$ plane set satisfies \eqref{eq:mp}.
\end{proposition}

\begin{proof}
By the Martin--Solovay consistency theorem \cite{MS}, start with $\MA+\neg\CH$. Force with countable partial functions from $\omega_1$ to the ground-model reals, ordered by extension. The union of any descending sequence of conditions of length $\omega$ is a lower bound. In particular, a name for a countable sequence of ordinals can be decided by successively deciding its entries and taking a lower bound. Thus the forcing adds no reals and preserves $\omega_1$. Since a countable domain always omits an ordinal below $\omega_1$, conditions hitting any specified real are dense, as are conditions defined at any specified ordinal below $\omega_1$. The generic union therefore witnesses CH.

Every Borel, analytic, coanalytic or $\Sigma^1_2$ set in the extension has a real code already in the ground model. Its interpretation is unchanged. Indeed, the well-foundedness of a Borel code is absolute here, and all real quantifiers in the definitions of the projective classes range over the same reals. Moreover, for each rational $s>0$ the assertion $\HH^s(E)=0$ can be tested by countable covers by rational balls of arbitrarily small diameter and cost. These covers are coded by reals as well. Hausdorff dimension is therefore unchanged.

Consequently each witness from Proposition~\ref{prop:full} remains a witness in the extension. There, given a $\Sigma^1_2$ set $E$, take an analytic $A\subseteq E$ with $\hd A=\hd E$. Apply the analytic projection theorem to $A$ and use
\[
   \hd\pi_\theta A\le \hd\pi_\theta E\le\min\{1,\hd E\}.
\]
This proves the assertion.
\end{proof}

\begin{remark}
In the extension the conclusion of Lemma~\ref{lem:add} fails already for $s=1$, since a line segment is a union of $\aleph_1$ singletons. The Borel and analytic witnesses survive because they are individually coded by reals.
\end{remark}

\section{A counterexample with prescribed angles}\label{sec:negative}

We begin in ZFC. A single zero-dimensional set will serve as a set of admissible radii and as a target for their projections. We reserve sparse digits of each radius for a code that will later determine which directions to control.

\begin{lemma}\label{lem:digits}
There are a Borel set $D\subseteq[-1,1]$ of Hausdorff dimension zero and a Borel map $b:(1/2,1)\to\Reals$ with the following property. For every countable $A\subseteq[-1,1]$ and every $w\in\Reals$ there exists $r\in D\cap(1/2,1)$ such that
\[
            b(r)=w \qquad\text{and}\qquad ar\in D\quad(a\in A).
\]
\end{lemma}

\begin{proof}
Let $N_0=8$, $N_{j+1}=N_j^2$ and $q_j=2N_j$. Define
\[
 D=\bigcap_{m=0}^\infty\bigcup_{j\ge m}
 \{y\in[-1,1]:\dist(y,2^{-q_j}\Z)\le 2^{-N_{j+1}}\}.
\]
At stage $j$ there are at most $2^{q_j+1}+1$ intervals of length $2^{1-N_{j+1}}$. For every $s>0$ the series $\sum_j 2^{q_j-sN_{j+1}}$ converges, so its tails give covers proving $\HH^s(D)=0$. Also $0\in D$.

Number binary places after the point starting at $1$, using terminating expansions for dyadic rationals. Let $b(r)(j)$ be the digit in place $N_j+3$. To prescribe $b(r)=w$, start with $N_0$ digits beginning with $10$. In each block of places $N_j+1,\ldots,N_{j+1}$ fix the first three digits as $0,1,w(j)$. The recurring pair $0,1$ ensures that the limit is never dyadic.

Choose a sequence $(a_j)$ in $A\cup\{1\}$ visiting every member infinitely often. After fixing the three digits of block $j$, the current prefix specifies a closed dyadic interval $I$ of length $2^{-N_j-3}$. If $a_j I$ meets $2^{-q_j}\Z$, take a preimage of a grid point in $I$ and choose a closed dyadic subinterval of $I$ of length $2^{-N_{j+1}}$ containing this preimage. Use its prefix to complete the block. If there is no grid point, complete the block arbitrarily. In the first case, $|a_j|\le1$ ensures that every continuation satisfies
\[
                   \dist(a_jr,2^{-q_j}\Z)\le 2^{-N_{j+1}}.
\]

For each fixed nonzero $a$ the ratio of the length of $aI$ to the mesh at a visit to $a$ is $|a|2^{N_j-3}$, which tends to infinity. Thus every sufficiently late visit to $a$ succeeds. Visits to zero always succeed. In particular the visits to $1$ put $r$ itself in $D$.
\end{proof}

\subsection*{Coding countable levels}
The purpose of the code is to assign countably many projection directions to a point. For any fixed direction, the assignment must include that direction at all points outside countably many rays. The nesting of the levels of $L$ will give precisely this property.

 Identify $2^\omega$ with the subsets of $\omega$. Fix a finite fragment $S$ of ZF, including Extensionality and Infinity, large enough that every transitive set model of $S+V=L$ is some $L_\alpha$ \cite[Lemmas 21.1 and 21.3]{Marks}. Under $V=L$ every real $x$ belongs to such a countable model. Indeed, reflect the finite theory to a sufficiently large $L_\lambda$ containing $x$, take a countable elementary substructure containing $x$ and all natural numbers, and apply the Mostowski collapse. The collapse fixes $x$.

Use a fixed pairing function to read $w\in 2^\omega$ as a binary relation on $\omega$. Let $W$ consist of those $w$ for which the relation is well-founded and the structure satisfies $S+V=L$. For $w\in W$ let $M_w$ be its transitive collapse. Then $W$ is coanalytic, since an infinite descending chain witnesses ill-foundedness and satisfaction of any fixed first-order sentence is Borel on structures with domain $\omega$.

We will use a sequence of Borel maps $x_n:2^\omega\to 2^\omega$ such that
\begin{equation}\label{eq:read}
    \{x_n(w):n\in\omega\}=M_w\cap 2^\omega \qquad(w\in W).
\end{equation}
For a node $n$ internally representing a subset of $\omega$, read bit $k$ by testing whether the internal numeral for $k$ belongs to $n$. Use the empty real for a node failing the subset test. For each fixed $k$ this is a Borel test, since the numeral is definable by a fixed first-order formula and quantifiers over the domain are countable. On $W$ the collapse has the standard natural numbers and contains the empty real, which gives \eqref{eq:read}.

\begin{theorem}\label{thm:cone}
Assume $V=L$. There exists a coanalytic set $E$ in the half-annulus
$\{r u_\theta:1/2<r<1,\ \theta\in\ang\}$ meeting every ray in that half-annulus, with all radii in $D$ and with
$\hd\pi_\psi E=0$ for every $\psi\in\ang$.
\end{theorem}

\begin{proof}
Fix a Borel isomorphism $c:\ang\to 2^\omega$ and put
$\psi_n(w)=c^{-1}(x_n(w))$. For $1/2<r<1$ and $\theta\in\ang$, use $w=b(r)$ and declare $r u_\theta\in E$ precisely when
\begin{align}
 &r\in D,\qquad w\in W,\qquad c(\theta)\in\{x_n(w):n\in\omega\},
       \label{eq:model}\\
 &r\cos(\theta-\psi_n(w))\in D \qquad\text{for all } n\in\omega.
       \label{eq:targets}
\end{align}
The polar coordinates are unique and Borel on this region. All tests other than $w\in W$ are Borel. In particular, the point supplies its own model code through $b(r)$, so the definition has no existential quantifier over codes. This proves coanalyticity.

Fix $\theta$. Take a countable level as above containing $c(\theta)$ and transport its membership relation to $\omega$ along a bijection. The resulting code $w\in W$ has $c(\theta)\in M_w$. Apply Lemma~\ref{lem:digits} to $w$ and the countable set
\[
                A=\{\cos(\theta-\psi_n(w)):n\in\omega\}.
\]
The resulting radius satisfies \eqref{eq:model} and \eqref{eq:targets}, so the ray meets $E$.

Now fix $\psi$ and choose a countable ordinal $\beta$ with $c(\psi)\in L_\beta$. For a point $r u_\theta\in E$, if $c(\psi)\in M_{b(r)}$, then \eqref{eq:targets} places its projection in $D$. Otherwise $M_{b(r)}=L_\alpha$ for some $\alpha<\beta$, by nesting of the constructible hierarchy. Thus $c(\theta)\in L_\beta$ by \eqref{eq:model}. In particular,
\begin{equation}\label{eq:inclusion}
  \pi_\psi E\subseteq D\,\cup
      \bigcup_{\theta\in\ang\,:\,c(\theta)\in L_\beta}
                 \cos(\theta-\psi)\,D .
\end{equation}
Since $L_\beta$ is countable, the right-hand side has dimension zero.
\end{proof}

\subsection*{Restricting the angles}
The condition $r\in D$ has two uses. It controls the exceptional rays in \eqref{eq:inclusion}, and it gives an upper bound on dimension after we restrict the angle to a regular Cantor set. The latter observation yields the following answer to \cite[Question 4]{Richter}.

\begin{corollary}\label{cor:small}
Assume $V=L$. For every $0<t\le1$ there is a coanalytic $E_t\subseteq\R^2$ such that
\[
            \hd E_t=t,\qquad
            \hd\pi_\psi E_t=0\quad\text{for every }\psi\in\ang .
\]
\end{corollary}

\begin{proof}
Take $K=[0,1]$ for $t=1$. For $0<t<1$ let $K\subset[0,1]$ be the Cantor set obtained by retaining at each step the two end intervals of relative length $\rho=2^{-1/t}$. Then $\hd K=t$ and $K$ can be covered by $O_t(d^{-t})$ intervals of length $d$ for $0<d<1$. Indeed, choose $n$ with $\rho^n\le d<\rho^{n-1}$. The $2^n$ basic intervals give the covering bound. An interval of length $d$ meets at most $2+\rho^{-1}$ intervals at level $n$, so the probability measure with mass $2^{-n}$ on each gives mass $O_t(d^t)$ to every such interval. This proves the lower bound on dimension.

Restrict $E$ from Theorem~\ref{thm:cone} to the angles in $K$, obtaining a coanalytic set $E_t$. Its angular image is exactly $K$. The angle map is Lipschitz on this sector since the radii exceed $1/2$ and the angular range has length at most one. Hence $\hd E_t\ge t$.

Conversely, $E_t$ is contained in the Lipschitz image of $K\times (D\cap(1/2,1))$ under $(\theta,r)\mapsto r u_\theta$. For $v>t$ cover $D$ by intervals of arbitrarily small lengths $d_i>0$ with $\sum_i d_i^{v-t}$ arbitrarily small. Above the $i$th interval the product is covered by $O_t(d_i^{-t})$ squares of side $d_i$. Their total $v$-cost is bounded by a constant times $\sum_i d_i^{v-t}$. Thus $\hd E_t\le t$, and the projections inherit the asserted bound from $E$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:preserve} gives the positive consistency assertion since every coanalytic set is $\Sigma^1_2$. For the other assertion, G\"odel's constructible universe gives the relative consistency of $\ZFC+V=L$, which implies CH. In this model Corollary~\ref{cor:small} with $t=1$ contradicts \eqref{eq:mp} in every direction.
\end{proof}

Every analytic subset of $E_t$ has dimension zero by \eqref{eq:mp}. Thus the same example also shows why the full-dimension witnesses of Proposition~\ref{prop:full} can fail to exist in $L$. For a related failure of compact approximation in Cantor space, see Slaman \cite{Slaman}.

\section{Borel sets without choice}\label{sec:zf}

In this section we work in $\ZF$. We compute Hausdorff dimension using covers given by sequences of sets. Exceptional directions are measured by Lebesgue outer measure. For $s>0$, the condition $\HH^s(E)=0$ can be tested with sequences of rational open balls of arbitrarily small mesh and total $s$-cost. For each member of positive diameter in a given cover, use the first enclosing ball of diameter less than four times that diameter in a fixed enumeration. For singletons use a summable budget of arbitrarily small total cost. This procedure requires no choice.

\subsection*{Sets with a Borel code}
A Borel code is a real coding a well-founded tree on $\omega$ whose leaves specify basic open sets and whose other nodes specify complementation or countable union. Combining a sequence of codes is immediate. Given only a sequence of sets, each of which has a code, obtaining a sequence of codes can require a choice principle.

\begin{proposition}\label{prop:coded}
In $\ZF$, every plane set with a Borel code satisfies \eqref{eq:mp}.
\end{proposition}

\begin{proof}
Let $c$ code $E$ and put $M=L[c]$. The model $M$ satisfies $\ZFC$. We interpret codes in the universe under consideration, so a superscript $M$ refers to the interpretation inside $M$.

We use the absoluteness of inclusion for Borel codes in $M$. Indeed, nonemptiness of a coded Borel set can be expressed as the existence of a branch through a tree on $\omega$ constructed from the code. One can take the branch to code a point together with truth values at every node and a witnessing child at each true union node. The local tests on these data are arithmetical and hence admit the usual tree representation. A branch in $M$ persists, and if there is none, a rank function in $M$ still rules out a branch in the ambient universe. Apply this to the difference of the two sets.

Let $d$ be the dimension of $E^M$ computed in $M$. For every rational $s>d$, the rational ball covers witnessing $\HH^s(E^M)=0$ in $M$ still cover $E$ by absoluteness of inclusion. Thus $\hd E\le d$.

Work in $M$. For each rational $0<t<\min\{1,d\}$ take a compact $K_t\subseteq E^M$ of dimension greater than $t$, using compact approximation for Borel sets \cite[Theorem~8.13]{MattilaBook}. By the classical projection theorem, a single null $G_\delta$ set $N$ contains all the sets
\[
             \{\theta\in\ang:\hd\pi_\theta K_t<t\}.
\]
Each of these sets has a Borel code that works also for new directions. Indeed, the displayed inequality is equivalent to the existence of a rational $0<s<t$ such that for every $n\ge1$ there is a finite cover of $\pi_\theta K_t$ by rational open intervals of total $s$-cost below $2^{-n}$. Finiteness suffices by compactness. To test a candidate union $U$ of bounded intervals, use a dense sequence $(z_j)$ coding $K_t$ by its closure. The test is
\[
             \inf_j\dist(\pi_\theta z_j,\R\setminus U)>0.
\]
The closure stays compact since the sequence is bounded.

Returning to the ambient universe, both $K_t\subseteq E$ and the inclusions of the exceptional sets in $N$ persist. The rational interval covers of $N$ from $M$ still witness its nullity. Thus for $\theta\notin N$ we have
\[
  \min\{1,d\}\le\hd\pi_\theta E\le\min\{1,\hd E\}\le\min\{1,d\}.
\]
This proves \eqref{eq:mp}.
\end{proof}

\subsection*{A Borel set with no code}
We adapt the angular construction of Section~\ref{sec:negative} to impose the projection conditions in countably many stages without choosing a sequence of enumerations.

\begin{proposition}\label{prop:fl}
Suppose that $\R$ is a countable union of countable sets. There exists a Borel set $E\subseteq\R^2$ such that
\[
           \hd E=1,\qquad \hd\pi_\psi E=0
                         \quad\text{for every }\psi\in\ang.
\]
\end{proposition}

\begin{proof}
Fix an enumeration $(q_j)_{j\ge1}$ of $\mathbb Q$ and put
\[
 U_k=\bigcup_{j\ge1}(q_j-2^{-k-j},q_j+2^{-k-j}),
 \qquad D_0=\bigcap_{k\ge1}U_k.
\]
Each $U_k$ is open and dense and contains zero. For every $s>0$ the displayed cover has total $s$-cost $\sum_{j\ge1}2^{s(1-k-j)}\to0$ as $k\to\infty$. Thus $\hd D_0=0$.

Fix a coding of real sequences by reals, for instance by interleaving their rational Dedekind cuts. Given an angle $\theta\in[0,1]$ and a real $e$ coding a sequence $(\psi_j)_{j\ge1}$ of real numbers, we can specify a radius $r(\theta,e)\in(1/2,1)$ such that
\begin{equation}\label{eq:radial}
       r(\theta,e)\cos(\theta-\psi_j)\in D_0
                         \qquad(j\ge1).
\end{equation}
Indeed, for each pair $(j,k)$ the condition $r\cos(\theta-\psi_j)\in U_k$ defines a dense open set of radii, even when the cosine vanishes. Process the pairs in a fixed order. Starting with $[5/8,7/8]$, at step $i$ take the first nondegenerate rational closed interval of length below $2^{-i}$ inside both the interior of the preceding interval and the required open set, using a fixed enumeration. The unique common point defines $r(\theta,e)$.

Write $\R=\bigcup_{n\ge1}A_n$ with $A_n$ increasing and countably infinite, by taking finite partial unions and adjoining $\mathbb Q$. Let $m(n)$ be the least $m$ for which some real in $A_m$ codes an enumeration of $A_n$, and put
\[
   C_n=\{e\in A_{m(n)}:e\text{ codes an enumeration of }A_n\}.
\]
For fixed $n$, an enumeration exists and its code lies in some $A_m$. We use \emph{all} codes in the nonempty countable set $C_n$. Put
\[
 E_n=\{r(\theta,e)u_\theta:\theta\in A_n\cap[0,1],\ e\in C_n\},
 \qquad E=\bigcup_{n\ge1}E_n.
\]
Each $E_n$ is countable as the image of a product of two countable sets. Thus each $E_n$ is Borel, and so is $E$ by closure of the Borel $\sigma$-algebra under countable unions.

Fix $\psi\in\ang$ and take $N$ with $\psi\in A_N$. By \eqref{eq:radial},
\[
             \pi_\psi E\subseteq D_0\cup\bigcup_{n<N}\pi_\psi E_n.
\]
Only finitely many countable sets occur on the right. Their union is countable in $\ZF$, so the projection has dimension zero.

Since $C_n\ne\varnothing$ for each $n$, the angular image of $E$ is $[0,1]$. The angle map is Lipschitz on our sector, so $\hd E\ge1$. Indeed, $\hd[0,1]=1$ in $\ZF$ by compactness and the length bound for finite interval covers. For the reverse bound, $E\subseteq\pi_0 E\times[0,1]$. Each interval of length $0<h\le1$ in a cover of $\pi_0 E$ gives a strip covered by at most $2/h$ squares of side $h$. For $v>1$, their total $v$-cost is at most $2(\sqrt2)^v h^{v-1}$. Applying this explicit subdivision to covers of arbitrarily small $(v-1)$-cost proves $\hd E\le1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zf}]
By G\"odel's constructible universe theorem, consistency of $\ZF$ implies consistency of $\ZFC$, where the classical projection theorem gives $\MPB$. Conversely, Feferman and L\'evy proved that the hypothesis of Proposition~\ref{prop:fl} is consistent relative to $\ZF$ \cite[Section~5.2]{AN}. In that model the proposition refutes $\MPB$ in every direction for a single Borel set. By Proposition~\ref{prop:coded} this set cannot have a Borel code.
\end{proof}

\begin{remark}
The two propositions give bounds on the choice needed for $\MPB$. Countable choice for sets of reals suffices, since it lets us choose codes for a sequence of individually coded Borel sets. The sets admitting codes then form a $\sigma$-algebra containing the open sets. In the other direction, $\MPB$ implies that $\R$ cannot be a countable union of countable sets.
\end{remark}

\subsection*{Use of artificial intelligence}
OpenAI's ChatGPT contributed to the mathematical arguments, including the coding construction, and was used to check references and to draft the manuscript.

\end{document}